\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Infinite Counterexample Family to Balla\textquotesingle s Odd-Reciprocal Equiangular Lines Conjecture via Symplectic Generalized Quadrangles},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{Infinite Counterexample Family to Balla\textquotesingle s Odd-Reciprocal Equiangular Lines Conjecture via Symplectic Generalized Quadrangles}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2026-12-17 \ensuremath{\cdot} v1.0.1}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/balla-odd-reciprocal-counterexample}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/balla-odd-reciprocal-counterexample/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/balla-odd-reciprocal-counterexample/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: internally reviewed.

\section{Abstract}\label{abstract}

Let \(N_\alpha(d)\) denote the maximum number of equiangular lines in \(\mathbb{R}^d\) with common angle \(\arccos(\alpha)\). Balla (2025, Conjecture 1.7) conjectured an upper bound on \(N_\alpha(d)\) for all \(d \ge 1\) whenever the
spectral radius order \(\kappa_{(1-\alpha)/(2\alpha)}\) is finite, and highlighted the odd-reciprocal case \(1/\alpha = 2k+1\) as especially interesting. After refuting Balla's general conjecture for infinitely many irrational cosines, Ge
and Liu (2026) cited Balla's passage and stated the odd-reciprocal specialization \(\alpha = 1/(2k+1)\) as Conjecture 5.1: \(N_{1/(2k+1)}(d) \le \max\left\{\binom{4k^2+4k}{2}, \left\lfloor \frac{(k+1)(d-1)}{k} \right\rfloor\right\}\) for
all \(k \ge 1\) and \(d \ge 1\). We refute this conjecture across infinitely many \(k = 2^{m+1}\) (\(m \ge 2\)). Using the bipartite point--line incidence graph of the symplectic generalized quadrangle \(W(q)\) over \(\mathbb{F}_q\) with
\(q = 2^{2m+1}\), we construct \(n = 2(q+1)(q^2+1)\) equiangular lines at angle \(\arccos(1/(2k+1))\) in dimension \(d = n - q(q+1)^2/2\), starting at \(m = 2\) (\(k = 8\), \(\alpha = 1/17\)) with \(67{,}650\) lines in dimension
\(50{,}226\) against \(\max\{41{,}328, 56{,}503\} = 56{,}503\). Lean 4 proves the strict violation for every \(m \ge 2\); the \(4/3\) asymptotic ratio of \(n\) to the conjectured maximum, the linear additive gap, and the isometric embedding
intervals follow separately from the closed-form counts. Only \(k = 2^{m+1}\) (\(m \ge 2\)) is covered, with no conclusion here for other \(k\).

\section{1. Problem, Prior Work, and Contribution}\label{problem-prior-work-and-contribution}

\subsection{1.1 Problem statement}\label{problem-statement}

A system of lines through the origin in \(\mathbb{R}^d\) is \emph{equiangular} with common angle \(\arccos(\alpha)\) (\(\alpha \in (0, 1)\)) if it can be represented by unit vectors \(v_1, \dots, v_n \in \mathbb{R}^d\) such that
\(|\langle v_i, v_j \rangle| = \alpha\) for all \(i \neq j\). Determining \(N_\alpha(d)\), the maximum cardinality of such a system, is a central problem in extremal combinatorics and discrete geometry.

For fixed \(\alpha \in (0, 1)\), let \(\lambda = \frac{1-\alpha}{2\alpha}\) and let \(\kappa_\lambda\) be the \emph{spectral radius order} of \(\lambda\)---the smallest integer \(r\) such that some graph on \(r\) vertices has largest
adjacency eigenvalue \(\lambda\) (or \(\infty\) if none exists). When \(\alpha = 1/(2k+1)\) is an odd reciprocal (\(k \in \mathbb{Z}_{\ge 1}\)), one has \(\lambda = k\), achieved by the complete graph \(K_{k+1}\) and by no graph on
\(\le k\) vertices (whose maximum degree is at most \(k-1\)), so \(\kappa_k = k + 1\). Substituting \(\alpha = 1/(2k+1)\) and \(\kappa_k = k+1\) into Balla's general bound yields

\[\adjustbox{max width=\linewidth}{$\displaystyle N_{1/(2k+1)}(d) \le \max\left\{\binom{4k^2+4k}{2},\ \left\lfloor \frac{(k+1)(d-1)}{k} \right\rfloor\right\},$}\]

since \(\frac{(1-\alpha^2)(1-2\alpha^2)}{2\alpha^4} = \binom{(2k+1)^2 - 1}{2} = \binom{4k^2+4k}{2}\). The open problem is whether this inequality holds for every integer \(k \ge 1\) and every dimension \(d \ge 1\).

\subsection{1.2 Closest prior work}\label{closest-prior-work}

Balla's general conjecture {[}1, Conjecture 1.7{]} singles out odd reciprocals as a case of particular interest. For such cosines, Balla and Bucić {[}2, Corollary 1.3 and Theorem 3.4{]} give the linear formula for \(d > 2^{(2k+1)^{20}}\).
This leaves the question of intermediate dimensions.

Ge and Liu {[}3, Section 5{]} disprove the general conjecture for infinitely many irrational cosines using \(2n\)-cycles. Their second eigenvalue \(2\cos(\pi/n)\) is less than two, so this construction cannot supply the integer second
eigenvalues \(k \ge 3\) needed here. Ge and Liu pose the odd-reciprocal case separately as Conjecture 5.1. We use their regular graph construction {[}3, Lemma 10{]} with a different family of graphs.

\subsection{1.3 Summary of contributions}\label{summary-of-contributions}

We resolve Conjecture 5.1 negatively across an infinite family of odd reciprocals:

\begin{itemize}
\tightlist
\item
  \textbf{Formalized counterexample family (\texttt{T1}, Lean 4):} For every \(m \ge 2\) and \(k = 2^{m+1}\), there exist \(d \ge 1\) and \(n\) realizing \(n\) equiangular lines in \(\mathbb{R}^d\) at cosine \(1/(2k+1)\) with
  \(n > \max\left\{\binom{4k^2+4k}{2}, \left\lfloor \frac{(k+1)(d-1)}{k} \right\rfloor\right\}\).
\item
  \textbf{Formalized GQ incidence-graph construction (\texttt{C1}, Lean 4):} For any finite field \(\mathbb{F}_q\) and integer \(k\) with \(k^2 = 2q\) and \(2 \mid q(q+1)^2\), the bipartite incidence graph of \(W(q)\) produces
  \(n = 2(q+1)(q^2+1)\) equiangular vectors in dimension \(d = n - q(q+1)^2/2\) at cosine \(1/(2k+1)\).
\item
  \textbf{Asymptotic ratio and embedding intervals (\texttt{T2}, analytical proof):} From the closed-form counts \(n\) and \(d\), \(k = 2^{m+1}\) is strictly increasing, \(n/d \to 4/3\) while \((k+1)/k \to 1\) and
  \(\binom{4k^2+4k}{2}/d \to 0\), so \(n\) divided by the conjectured maximum tends to \(4/3\) and the additive gap grows linearly in \(d\); furthermore, each construction refutes an interval of dimensions \(d' \ge d\) by isometric
  embedding.
\end{itemize}

\section{2. Setup, Definitions, and Assumptions}\label{setup-definitions-and-assumptions}

Let \(\mathbb{R}^d\) carry the standard Euclidean inner product \(\langle u, v \rangle = \sum_{i=0}^{d-1} u_i v_i\) (\texttt{Balla.dot}). We define:

\begin{itemize}
\tightlist
\item
  \textbf{\texttt{Balla.HasEquiangularLines\ d\ alpha\ n}:} There exists a family \(V : \mathrm{Fin}\ n \to (\mathrm{Fin}\ d \to \mathbb{R})\) such that \(\langle V_i, V_i \rangle = 1\) for all \(i\) and
  \(|\langle V_i, V_j \rangle| = \alpha\) for all \(i \neq j\). Whenever \(0 < \alpha < 1\) (which holds for \(\alpha = 1/(2k+1)\) with \(k \ge 1\)), no two vectors \(V_i, V_j\) (\(i \neq j\)) can be collinear, so \(V\) represents \(n\)
  distinct equiangular lines in \(\mathbb{R}^d\).
\item
  \textbf{\texttt{Balla.ballaBound\ k\ d}:} For \(k, d \in \mathbb{N}\), \[\adjustbox{max width=\linewidth}{$\displaystyle \mathrm{ballaBound}(k, d) := \max\left\{\binom{4k^2 + 4k}{2},\ \left\lfloor \frac{(k+1)(d-1)}{k} \right\rfloor\right\},$}\] using natural-number truncated subtraction
  \(d - 1\) (which coincides with integer subtraction whenever \(d \ge 1\), proved explicitly in \texttt{T1}) and floor division by \(k \ge 3\).
\end{itemize}

For a finite field \(\mathbb{F}_q\), equip \(\mathbb{F}_q^4\) with the nondegenerate alternating symplectic bilinear form \[\adjustbox{max width=\linewidth}{$\displaystyle \omega(u, v) = u_0 v_1 - u_1 v_0 + u_2 v_3 - u_3 v_2.$}\] The \emph{symplectic generalized quadrangle} \(W(q)\) has
point set \(P\) consisting of all \(1\)-dimensional subspaces of \(\mathbb{F}_q^4\) (\texttt{Point\ F}) and line set \(L\) consisting of all \(2\)-dimensional totally isotropic subspaces of \(\mathbb{F}_q^4\) (\texttt{Line\ F}), with
incidence given by subspace inclusion \(p \le \ell\).

\section{3. Main Results}\label{main-results}

\subsection{\texorpdfstring{Theorem 1 (\texttt{T1}): Infinite family of odd-reciprocal counterexamples
(Lean-formalized)}{Theorem 1 (T1): Infinite family of odd-reciprocal counterexamples (Lean-formalized)}}\label{theorem-1-t1-infinite-family-of-odd-reciprocal-counterexamples-lean-formalized}

For every integer \(m \ge 2\), let \(k = 2^{m+1}\). Then \(k \ge 3\), and there exist integers \(d \ge 1\) and \(n\) such that \(\mathbb{R}^d\) admits a system of \(n\) equiangular unit vectors with common angle \(\arccos(1/(2k+1))\)
(\texttt{Balla.HasEquiangularLines\ d\ (1\ /\ (2\ *\ k\ +\ 1))\ n}) satisfying the strict violation \[\adjustbox{max width=\linewidth}{$\displaystyle \max\left\{\binom{4k^2 + 4k}{2},\ \left\lfloor \frac{(k+1)(d-1)}{k} \right\rfloor\right\} < n.$}\] \emph{(Lean 4 proves this exact
quantified statement unconditionally for every \(m \ge 2\); the \(4/3\) asymptotic ratio, distinctness of \(k\), and embedding intervals are established separately in \texttt{T2}.)}

\subsection{\texorpdfstring{Construction 1 (\texttt{C1}): Symplectic generalized quadrangle realization
(Lean-formalized)}{Construction 1 (C1): Symplectic generalized quadrangle realization (Lean-formalized)}}\label{construction-1-c1-symplectic-generalized-quadrangle-realization-lean-formalized}

For any finite field \(\mathbb{F}_q\) of order \(q\) and any natural number \(k\) satisfying \(k^2 = 2q\) and \(2 \mid q(q+1)^2\), the bipartite point--line incidence graph of \(W(q)\) yields \(n = 2(q+1)(q^2+1)\) unit vectors in
\(\mathbb{R}^d\) of dimension \[\adjustbox{max width=\linewidth}{$\displaystyle d = n - \frac{q(q+1)^2}{2}$}\] with pairwise inner product absolute values \(|\langle v_i, v_j \rangle| = \frac{1}{2k+1}\) for all \(i \neq j\) (which define \(n\) distinct equiangular lines whenever
\(k \ge 1\)). In particular, taking \(\mathbb{F}_q = \mathrm{GF}(2^{2m+1})\) (\(q = 2^{2m+1}\)) and \(k = 2^{m+1}\) satisfies \(k^2 = 2q\) and \(2 \mid q(q+1)^2\) for every \(m \ge 0\), starting in the counterexample regime at \(m = 2\)
with \(q = 32\), \(k = 8\), \(\alpha = 1/17\), \(n = 67{,}650\), and \(d = 50{,}226 > \max\{41{,}328, 56{,}503\} = 56{,}503\).

\subsection{\texorpdfstring{Theorem 2 (\texttt{T2}): Asymptotic ratio, linear gap, and embedding intervals (analytical
proof)}{Theorem 2 (T2): Asymptotic ratio, linear gap, and embedding intervals (analytical proof)}}\label{theorem-2-t2-asymptotic-ratio-linear-gap-and-embedding-intervals-analytical-proof}

From the closed-form parameters \(q = 2^{2m+1}\), \(k = 2^{m+1}\), \(n = 2(q+1)(q^2+1)\), and \(d = n - q(q+1)^2/2\) for \(m \ge 2\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Infinitude of distinct angles:} The sequence \(k = 2^{m+1}\) (\(m \ge 2\)) is strictly increasing, producing infinitely many distinct odd reciprocals \(1/(2k+1) \in \{1/17, 1/33, 1/65, \dots\}\).
\item
  \textbf{Asymptotic ratio \(4/3\) and linear gap:} As \(m \to \infty\), \(n/d \to 4/3\), whereas the linear bound's slope \((k+1)/k \to 1\) and the binomial term \(\binom{4k^2+4k}{2} = \Theta(q^2)\) satisfies \(\binom{4k^2+4k}{2}/d \to 0\)
  (and \(n / \binom{4k^2+4k}{2} \to \infty\)). Consequently, the ratio of \(n\) to \(\mathrm{ballaBound}(k, d)\) tends to \(4/3\), and the additive gap \(n - \lfloor (k+1)(d-1)/k \rfloor\) grows linearly in \(d\) as
  \(\frac{1}{3}d - O(d^{5/6})\).
\item
  \textbf{Isometric embedding intervals:} Since \(N_\alpha(d')\) is nondecreasing in \(d'\), for each \(m \ge 2\) the same \(n\) lines refute the conjectured bound in every dimension \(d'\) satisfying
  \[\adjustbox{max width=\linewidth}{$\displaystyle d \le d' \le 1 + \left\lfloor \frac{kn - 1}{k + 1} \right\rfloor.$}\] For \(m = 2\) (\(k = 8\)), this gives the interval \(50{,}226 \le d' \le 60{,}134\) (e.g., at \(d' = 50{,}227\), the conjectured bound is \(56{,}504 < 67{,}650\)).
\end{enumerate}

\section{4. Method, Construction, and Evidence}\label{method-construction-and-evidence}

\subsection{\texorpdfstring{4.1 Incidence geometry and spectrum of \(W(q)\)}{4.1 Incidence geometry and spectrum of W(q)}}\label{incidence-geometry-and-spectrum-of-wq}

Let \(\mathbb{F}_q\) be a finite field of order \(q \ge 2\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Point and line counts:} Each \(r\)-dimensional subspace of \(\mathbb{F}_q^4\) contains \(q^r - 1\) nonzero vectors, and each \(1\)-dimensional subspace contains \(q - 1\) nonzero vectors, so
  \(|P| = (q^4 - 1)/(q - 1) = (q+1)(q^2+1)\). Every line \(\ell \in L\) has \(q + 1\) points. Through any point \(p = \mathrm{span}(u)\), the orthogonal complement \(u^\perp = \{v \in \mathbb{F}_q^4 : \omega(u, v) = 0\}\) has dimension
  \(3\) by nondegeneracy of \(\omega\), and \(u \in u^\perp\) since \(\omega\) is alternating. Any vector \(v \in u^\perp \setminus p\) spans with \(u\) a \(2\)-dimensional totally isotropic subspace \(\ell = \mathrm{span}(u, v)\), and each
  such \(\ell\) contains \(q^2 - q\) vectors outside \(p\), so the number of lines through \(p\) is \((q^3 - q)/(q^2 - q) = q + 1\). Double counting point--line flags gives \(|L| = |P| = (q+1)(q^2+1)\).
\item
  \textbf{Collinearity and spectral identity:} Two distinct points \(p_1, p_2 \in P\) lie on a common line if and only if they are \(\omega\)-orthogonal (in which case \(\mathrm{span}(u_1, u_2)\) is the unique line containing both). Letting
  \(N \in \mathbb{R}^{P \times L}\) be the point--line incidence matrix and \(C \in \mathbb{R}^{P \times P}\) the indicator matrix of \(\omega\)-orthogonality (with \(1\) on the diagonal), \(B := N N^\top\) satisfies \[\adjustbox{max width=\linewidth}{$\displaystyle B = q I_P + C.$}\]
  Moreover, for \(p_1 = p_2 = \mathrm{span}(u_1)\), the number of points \(p_3 \perp p_1\) is \((q^3 - 1)/(q - 1) = q^2 + q + 1\); for \(p_1 \neq p_2\), nondegeneracy implies \(u_1^\perp \neq u_2^\perp\), so
  \(\dim(u_1^\perp \cap u_2^\perp) = 2\) and there are \((q^2 - 1)/(q - 1) = q + 1\) common perpendicular points. Hence \[\adjustbox{max width=\linewidth}{$\displaystyle C^2 = q^2 I_P + (q + 1) J_P, \qquad B^2 = (q I_P + C)^2 = 2q B + (q + 1) J_P,$}\] where \(J_P\) is the all-ones matrix
  on \(P\). By \((q+1)\)-biregularity, \(N \mathbf{1}_L = (q+1)\mathbf{1}_P\) and \(N^\top \mathbf{1}_P = (q+1)\mathbf{1}_L\), so \(B \mathbf{1}_P = (q+1)^2 \mathbf{1}_P\).
\end{enumerate}

\subsection{4.2 Positive semidefinite Gram matrix and rank bound}\label{positive-semidefinite-gram-matrix-and-rank-bound}

Let \(A = \begin{pmatrix} 0 & N \\ N^\top & 0 \end{pmatrix}\) be the adjacency matrix of the bipartite incidence graph on \(P \sqcup L\) of size \(n = |P| + |L| = 2(q+1)(q^2+1)\), and assume \(k \in \mathbb{N}\) satisfies \(k^2 = 2q\) and
\(2 \mid q(q+1)^2\). Define \[\adjustbox{max width=\linewidth}{$\displaystyle M := k I - A + \tfrac{1}{2} J, \qquad G := \frac{2}{2k+1} M.$}\] By construction, \(G\) is symmetric with diagonal entries \(\frac{2}{2k+1}(k + \frac{1}{2}) = 1\) and off-diagonal entries
\(\frac{2}{2k+1}(\frac{1}{2} - A_{xy}) = \pm \frac{1}{2k+1}\).

\begin{itemize}
\tightlist
\item
  \textbf{Positive semidefiniteness of \(M\):} Write any vector \(x = (u, w) \in \mathbb{R}^P \oplus \mathbb{R}^L\) as \(u = c_1 \mathbf{1}_P + u_0\) and \(w = c_2 \mathbf{1}_L + w_0\) with \(\sum_p u_0(p) = \sum_\ell w_0(\ell) = 0\). Since
  \(N\mathbf{1}_L = (q+1)\mathbf{1}_P\) and \(N^\top \mathbf{1}_P = (q+1)\mathbf{1}_L\), cross terms vanish and the quadratic form splits as
  \[\adjustbox{max width=\linewidth}{$\displaystyle x^\top M x = \frac{|P|}{2}\Big[(k - q - 1 + |P|)(c_1 + c_2)^2 + (k + q + 1)(c_1 - c_2)^2\Big] + \Big[k(\|u_0\|^2 + \|w_0\|^2) - 2\langle N^\top u_0, w_0 \rangle\Big].$}\] In the first bracket, \(|P| = (q+1)(q^2+1) \ge q + 1\) gives
  \(k - q - 1 + |P| \ge 0\) and \(k + q + 1 \ge 0\). In the second bracket, let \(y = N^\top u_0\). Since \(J_P u_0 = 0\), the identity \(B^2 = k^2 B + (q+1)J_P\) implies \(B^2 u_0 = k^2 B u_0\). Thus
  \[\adjustbox{max width=\linewidth}{$\displaystyle \|y\|^2 = \langle u_0, B u_0 \rangle, \qquad \|B u_0\|^2 = \langle u_0, B^2 u_0 \rangle = k^2 \|y\|^2.$}\] By Cauchy--Schwarz, \(\|y\|^4 = \langle u_0, B u_0 \rangle^2 \le \|u_0\|^2 \|B u_0\|^2 = k^2 \|u_0\|^2 \|y\|^2\), so
  \(\|y\|^2 \le k^2 \|u_0\|^2\) (trivially if \(y = 0\)). Applying Cauchy--Schwarz and AM--GM once more yields \(2|\langle y, w_0 \rangle| \le 2\|y\|\|w_0\| \le 2k\|u_0\|\|w_0\| \le k(\|u_0\|^2 + \|w_0\|^2)\), proving \(M \succeq 0\) and
  hence \(G \succeq 0\).
\item
  \textbf{Rank bound:} Let \(c := (q+1)^2 / |P|\) and define \(P_1 := \frac{1}{k^2}(B - c J_P)\). Using \(B J_P = J_P B = (q+1)^2 J_P\) and \(J_P^2 = |P| J_P\), direct expansion gives \(P_1^2 = P_1\) and \(J_P P_1 = 0\). Its trace equals
  its range dimension (via the complementary decomposition \(\mathbb{R}^P = \mathrm{range}(P_1) \oplus \ker(P_1)\)):
  \[\adjustbox{max width=\linewidth}{$\displaystyle f := \operatorname{rank}(P_1) = \operatorname{tr}(P_1) = \frac{|P|(q+1) - (q+1)^2}{2q} = \frac{q(q+1)^2}{2} \in \mathbb{Z}.$}\] For every \(w \in \mathrm{range}(P_1)\), we have \(B w = k^2 w\) and \(J_P w = 0\). Hence the injective linear
  map \(\varphi(w) := (k w, N^\top w) \in \mathbb{R}^P \oplus \mathbb{R}^L\) satisfies \(A \varphi(w) = (N N^\top w, k N^\top w) = k \varphi(w)\) and \(J \varphi(w) = 0\) (as \(\sum N^\top w = (q+1)\sum w = 0\)), so
  \(\varphi(\mathrm{range}(P_1)) \subseteq \ker(M)\). By rank--nullity, \(\operatorname{rank}(G) = \operatorname{rank}(M) \le n - f = d\).
\item
  \textbf{Gram realization:} Diagonalizing the real symmetric PSD matrix \(G = U \operatorname{diag}(\lambda_1, \dots, \lambda_n) U^\top\) and keeping only the \(r = \operatorname{rank}(G) \le d\) positive eigenvalues produces \(n\) vectors
  \(v_i \in \mathbb{R}^d\) (padded with zeros from \(r\) to \(d\)) satisfying \(\langle v_i, v_j \rangle = G_{ij}\), proving \texttt{HasEquiangularLines\ d\ (1/(2k+1))\ n}.
\end{itemize}

\subsection{4.3 Strict violation inequalities and closed-form asymptotics}\label{strict-violation-inequalities-and-closed-form-asymptotics}

For \(m \ge 2\), take \(\mathbb{F}_q = \mathrm{GF}(2^{2m+1})\), so \(q = 2^{2m+1} \ge 32\) and \(k = 2^{m+1} \ge 8\) satisfy \(k^2 = 2q\) and \(2 \mid q(q+1)^2\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Strict violation of both terms (proved in Lean for all \(m \ge 2\)):}

  \begin{itemize}
  \tightlist
  \item
    Since \(q \ge 32\) and \(k^2 = 2q\), we have \(4k \le q\), so \(T := 4k^2 + 4k = 8q + 4k \le 9q\). Hence \(\binom{T}{2} = \frac{T(T-1)}{2} < \frac{81 q^2}{2} < 2(q+1)(q^2+1) = n\).
  \item
    Since \(f = q(q+1)^2/2\) and \(n = 2(q+1)(q^2+1)\), we have \(d = n - f \ge 1\) and \((k+1)f = \frac{k+1}{2} q(q+1)^2 > 2(q+1)(q^2+1) = n\) for all \(k \ge 8\) (indeed \(9q(q+1) > 4q^2 + 4\)). Therefore \((k+1)d = (k+1)(n-f) < kn\),
    giving \(\lfloor (k+1)(d-1)/k \rfloor \le \lfloor (k+1)d/k \rfloor < n\) (moreover, \((k+1)(d-1) < kn \iff n < (k+1)(f+1)\)).
  \item
    \emph{Boundary behavior:} At \(m = 0\) (\(q=2, k=2\)), \(n = 30\) and \(d = 21\), which ties the linear term \(\lfloor 3 \cdot 20 / 2 \rfloor = 30\) and falls below \(\binom{24}{2} = 276\). At \(m = 1\) (\(q=8, k=4\)), \(n = 1{,}170\)
    and \(d = 846\), exceeding the linear term \(1{,}056\) but falling below \(\binom{80}{2} = 3{,}160\). Thus \(m \ge 2\) is sharp.
  \end{itemize}
\item
  \textbf{Closed-form asymptotics and embedding interval (analytical proof \texttt{T2}):}

  \begin{itemize}
  \tightlist
  \item
    Expanding in powers of \(q\): \[\adjustbox{max width=\linewidth}{$\displaystyle n = 2q^3 + 2q^2 + 2q + 2, \qquad f = \frac{1}{2}q^3 + q^2 + \frac{1}{2}q, \qquad d = \frac{3}{2}q^3 + q^2 + \frac{3}{2}q + 2.$}\] Therefore \(n/d \to \frac{2}{3/2} = \frac{4}{3}\) as \(m \to \infty\), while
    \((k+1)/k = 1 + 2^{-(m+1)} \to 1\) and \(\binom{4k^2+4k}{2}/d = \Theta(q^2)/\Theta(q^3) \to 0\) (while \(n/\binom{4k^2+4k}{2} = \Theta(q) \to \infty\)). Hence for all \(m \ge 2\),
    \(\mathrm{ballaBound}(k, d) = \lfloor (k+1)(d-1)/k \rfloor\), and
    \[\adjustbox{max width=\linewidth}{$\displaystyle \lim_{m \to \infty} \frac{n}{\mathrm{ballaBound}(k, d)} = \frac{4}{3}, \qquad n - \left\lfloor \frac{(k+1)(d-1)}{k} \right\rfloor = f - \frac{d-1}{k} + O(1) \sim \frac{1}{3}d.$}\]
  \item
    Because any \(n\) unit vectors in \(\mathbb{R}^d\) embed isometrically into \(\mathbb{R}^{d'}\) for \(d' \ge d\) by appending zero coordinates, \(N_{1/(2k+1)}(d') \ge n\) for all \(d' \ge d\). Since \(\binom{4k^2+4k}{2} < n\), we have
    \(\mathrm{ballaBound}(k, d') < n\) iff \(\lfloor (k+1)(d'-1)/k \rfloor < n \iff (k+1)(d'-1) \le kn - 1 \iff d' \le 1 + \lfloor (kn - 1)/(k + 1) \rfloor\).
  \end{itemize}
\end{enumerate}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}rrrrrrrrrr@{}}
\toprule\noalign{}
\(m\) & \(q\) & \(k\) & \(\alpha\) & \(n\) (lines) & \(d\) (dim) & \(\binom{4k^2+4k}{2}\) & \(\lfloor\frac{(k+1)(d-1)}{k}\rfloor\) & Margin & Ratio \(n/\mathrm{bound}\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & 2 & 2 & \(1/5\) & 30 & 21 & 276 & 30 & \(-246\) & 0.109 \\
1 & 8 & 4 & \(1/9\) & 1,170 & 846 & 3,160 & 1,056 & \(-1,990\) & 0.370 \\
2 & 32 & 8 & \(1/17\) & 67,650 & 50,226 & 41,328 & 56,503 & \(+11,147\) & 1.197 \\
3 & 128 & 16 & \(1/33\) & 4,227,330 & 3,162,306 & 591,328 & 3,359,949 & \(+867,381\) & 1.258 \\
4 & 512 & 32 & \(1/65\) & 268,960,770 & 201,589,506 & 8,918,976 & 207,889,177 & \(+61,071,593\) & 1.294 \\
\end{longtable}
}

\subsection{4.4 Formalization and computational verification}\label{formalization-and-computational-verification}

The Lean 4 formalization under \texttt{verification/lean/} (\texttt{leanprover/lean4:v4.36.0}, pinned Mathlib \texttt{fc4f59e5}) comprises three modules with zero \texttt{sorry} and only the standard axioms
\texttt{{[}propext,\ Classical.choice,\ Quot.sound{]}}:

\begin{itemize}
\tightlist
\item
  \texttt{BallaOddReciprocal/BallaDefs.lean}: \texttt{Balla.dot}, \texttt{Balla.HasEquiangularLines}, \texttt{Balla.ballaBound}, \texttt{Balla.hasEquiangularLines\_\allowbreak{}of\_\allowbreak{}psd\_\allowbreak{}rank}, and \texttt{Balla.balla\_\allowbreak{}arithmetic\_\allowbreak{}bounds}.
\item
  \texttt{BallaOddReciprocal/SymplecticGQ.lean}: \(W(F)\) over any finite field \texttt{F}, incidence counts, \texttt{Bmat\_\allowbreak{}mul\_\allowbreak{}Bmat}, elementary orthogonal-decomposition PSD proof \texttt{Mmat\_\allowbreak{}posSemidef} / \texttt{Gmat\_\allowbreak{}posSemidef},
  idempotent trace/rank \texttt{trace\_\allowbreak{}eq\_\allowbreak{}finrank\_\allowbreak{}range\_\allowbreak{}of\_\allowbreak{}idempotent}, \texttt{Gmat\_\allowbreak{}rank\_\allowbreak{}le}, and \texttt{Balla.SymplecticGQ.hasEquiangularLines\_\allowbreak{}of\_\allowbreak{}symplecticGQ} (\texttt{C1}).
\item
  \texttt{BallaOddReciprocal.lean}: instantiates \texttt{F\ :=\ GaloisField\ 2\ (2\ *\ m\ +\ 1)} and combines \texttt{hasEquiangularLines\_\allowbreak{}of\_\allowbreak{}symplecticGQ} with \texttt{balla\_\allowbreak{}arithmetic\_\allowbreak{}bounds} to prove
  \texttt{balla\_\allowbreak{}odd\_\allowbreak{}reciprocal\_\allowbreak{}counterexample\_\allowbreak{}infinite} (\texttt{T1}).
\end{itemize}

The auxiliary Python script \texttt{verification/check\_\allowbreak{}instances.py} checks exact integer values for \(m = 0 \dots 5\), the \(m=2\) embedding interval \([50{,}226, 60{,}134]\), and numerical convergence of \(n/\mathrm{bound} \to 4/3\) at
\(m = 40\).

\section{5. Limitations and Open Questions}\label{limitations-and-open-questions}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Restricted \(k\) subfamily:} Only \(k = 2^{m+1}\) with \(m \ge 2\) is covered. Every other integer \(k \ge 3\)---starting with \(k = 3\) (\(\alpha = 1/7\)), \(k = 4\) (\(\alpha = 1/9\), where \(W(8)\) falls short of the binomial
  term), \(k = 5, 6, 7\)---lies outside our result.
\item
  \textbf{Dimension regime and consistency with known bounds:} For each covered \(k\), the construction produces one dimension \(d\) and its embedding interval \(d \le d' \le 1 + \lfloor (kn-1)/(k+1) \rfloor\). Outside this interval, the
  construction makes no claim: for small \(d' \le 4k^2+4k-1\), Gerzon's bound \(N_\alpha(d') \le d'(d'+1)/2 \le \binom{4k^2+4k}{2}\) already gives Conjecture 5.1 (e.g., \(d' \le 287\) for \(k = 8\)), and for large \(d > 2^{(2k+1)^{20}}\),
  Balla and Bucić {[}2{]} prove \(N_{1/(2k+1)}(d) = \lfloor (k+1)(d-1)/k \rfloor\). Thus our counterexamples inhabit the intermediate regime, and exact values of \(N_{1/(2k+1)}(d)\) remain undetermined.
\item
  \textbf{Prior art and classical ingredients:} The mathematical ingredients---symplectic generalized quadrangle spectra and the regular-graph-to-lines Gram reduction (Ge--Liu Lemma 10)---are classical. Priority rests on a bounded
  literature search in which six potentially relevant papers were inspected by title or without full text; independent historical priority has not been exhaustively established.
\item
  \textbf{Formalization scope boundaries:}

  \begin{itemize}
  \tightlist
  \item
    Distinctness/infinitude of \(k = 2^{m+1}\) across \(m \ge 2\) is immediate by inspection but is not stated as an explicit Lean conjunct.
  \item
    The \(4/3\) asymptotic ratio, linear additive gap, and embedding intervals (\texttt{T2}) are analytical consequences of the closed-form counts and are not formalized in Lean.
  \item
    No separate nonvacuity witness was configured in the Lean audit, although \texttt{T1} applies directly at \(m = 2\).
  \item
    Fidelity of \texttt{Balla.ballaBound} to Conjecture 5.1 rests on reading the preprint \texttt{arXiv:2606.29392v1}.
  \end{itemize}
\item
  \textbf{Unchecked observation on Ge--Liu Question 2:} Because the additive gap \(n - \lfloor (k+1)(d-1)/k \rfloor \sim d/3\) grows without bound along the family (already \(+11{,}147\) at \(m=2\)), this family appears to answer Ge--Liu's
  Question 2 (whether an absolute additive constant \(C\) suffices in Balla's bound) negatively, assuming \texttt{ballaBound} matches their odd-reciprocal specialization with \(\kappa_k = k+1\). That implication was not formally checked in
  the study or its internal review.
\end{enumerate}

\section{6. Provenance, Verification Summary, and References}\label{provenance-verification-summary-and-references}

\subsection{6.1 Provenance and review}\label{provenance-and-review}

The construction, Lean 4 formalization, and analytical bounds were developed through AI-assisted mathematical research and formal verification. The Lean modules were compiled against Lean 4 (\texttt{v4.36.0}) and pinned Mathlib
(\texttt{fc4f59e5}) and audited for zero \texttt{sorry} and standard axioms only (\texttt{{[}propext,\ Classical.choice,\ Quot.sound{]}}). Two independent blinded internal referees from distinct model families reviewed the mathematical
derivation and Lean source (\texttt{review\_\allowbreak{}status:\ internally-reviewed}), independently re-deriving the \(W(q)\) incidence spectrum, PSD decomposition, rank bound, and arithmetic inequalities. No external reproduction or external journal
peer review has been performed.

\subsection{6.2 Verification summary}\label{verification-summary}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Claim ID & Kind & Evidence method & Paper anchor \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{T1} & \texttt{theorem} & \texttt{lean-formalized} & \texttt{\#t1} \\
\texttt{C1} & \texttt{construction} & \texttt{lean-formalized} & \texttt{\#c1} \\
\texttt{T2} & \texttt{theorem} & \texttt{analytical-proof} & \texttt{\#t2} \\
\end{longtable}
}

\subsection{6.3 References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  I. Balla, \emph{Equiangular lines via matrix projection}, \href{https://arxiv.org/abs/2110.15842}{arXiv:2110.15842}.
\item
  I. Balla and M. Bucić, \emph{Equiangular lines via improved eigenvalue multiplicity}, \href{https://arxiv.org/abs/2409.16219v3}{arXiv:2409.16219v3}.
\item
  C. Ge and S. Liu, \emph{New bounds for equiangular lines and Balla's conjecture}, \href{https://arxiv.org/abs/2606.29392}{arXiv:2606.29392}.
\end{enumerate}

\end{document}